\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=25.5mm,vmargin=25mm]{geometry}
\usepackage{xcolor,tikz}
\usetikzlibrary{calc}
\definecolor{ink}{HTML}{263D55}
\definecolor{tealEdge}{HTML}{007B76}
\definecolor{ochre}{HTML}{AE531E}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=5pt]{caption}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Xizhi Liu},pdftitle={Can flag algebra prove Turán's tetrahedron conjecture?}}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\K}{K_4^{(3)}}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\ex}{ex}
\title{\Large\bfseries Can flag algebra prove Turán's tetrahedron conjecture?}
\author{\normalsize Xizhi Liu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In this probably soon-to-be-outdated note, we try to show why Tur\'an's tetrahedron conjecture (assuming it is true) cannot be proved using only finitely many standard flag algebra inequalities. We prove unconditionally that the standard flag algebra bound of order $n$ is at least $5/9+cn^{-6}$ for some absolute constant $c>0$. The obstruction comes from a single negative coefficient in the cubic polynomial that measures the loss in density when we modify Tur\'an's construction on two small vertex classes.

The same obstruction can occur even when the Tur\'an density is known. For every even $r\ge4$, we construct connected $r$-graphs $F\subsetneq H$ with $\pi(F)=\pi(H)$. The flag bound for $F$ is exact on $v(F)$ vertices, whereas for $H$ it exceeds the common density by at least $c_r n^{-4}$ at every order $n\ge r$.

All proofs were obtained by GPT 6.3.
\end{abstract}

\section{Introduction}

A \emph{tetrahedron} is the $3$-graph $\K$ consisting of all four triples on four vertices. Tur\'an~\cite{Turan} conjectured that its Tur\'an density is $5/9$. To see the lower bound, color the vertices independently and uniformly with three colors $A,B,C$. Take all triples of types $AAB$, $BBC$, $CCA$ and $ABC$. Their total probability is $(3+3+3+6)/27=5/9$. Among four vertices, three of the same color give a missing triple. In a $2+2$ split, only one of the two possible color patterns gives an edge. In a $2+1+1$ split, only one of the two remaining vertices completes the repeated pair to an edge.

Razborov~\cite{Raz07} introduced flag algebras. His six-vertex calculation~\cite{Raz10} suggested the upper bound $0.561666$, which Baber and Talbot~\cite{BT} verified. Keevash~\cite[Section~7]{Kee11} asked whether flag algebras could solve all hypergraph Tur\'an problems. Pikhurko~\cite[p.~451]{Pik14} asked whether every valid rational upper bound for a finite forbidden family has a finite proof in Razborov's Cauchy--Schwarz calculus. Here we ask whether the standard flag inequalities on a bounded number of vertices suffice to prove the bound $5/9$ for the tetrahedron.

Let $\F$ be a family of $r$-graphs. A copy of a forbidden $r$-graph need not be induced. Write $\ex(N,\F)$ for the maximum number of edges in an $\F$-free $r$-graph on $N$ vertices and $\pi(\F)$ for the limit of $\ex(N,\F)/\binom Nr$. This limit exists by averaging. We omit braces for a single forbidden $r$-graph.

For $n\ge r$, let $L$ denote expectation under a relabeling-invariant probability distribution on the $\F$-free $r$-graphs on $[n]$. Write $p(L)$ for the probability that $[r]$ is an edge. Let $Z,U,U'$ be disjoint lists of vertices with $|U|=|U'|$. A \emph{test} $f(Z,U)$ is a real function of the labeled $r$-graph induced by $Z$ and $U$. The vertices in $Z$ are the \emph{roots}. Let $b_n(\F)$ be the maximum of $p(L)$ subject to the \emph{flag inequalities}
\begin{equation}\label{eq:flag}
 Q_f(L)\coloneqq L\big(f(Z,U)f(Z,U')\big)\ge0
 \qquad\text{for all tests with } |Z|+2|U|\le n.
\end{equation}
We call $|Z|+2|U|$ the \emph{order} of the test. The quantity $b_n(\F)$ is the standard uncolored flag algebra semidefinite bound. The quadratic form in the values of $f$ splits into blocks according to the $r$-graph on $Z$. By relabeling, we may average $f$ over permutations of its free vertices without changing $Q_f$. Taking $U$ empty allows us to test the probability of each labeled $r$-graph.

\begin{theorem}\label{thm:tetra}
There is an absolute constant $c>0$ such that for every $n\ge3$,
\[
                              b_n(\K)\ge \frac59+\frac{c}{n^6}.
\]
\end{theorem}

The bounds $b_n(\F)$ decrease to $\pi(\F)$. Indeed, restriction preserves \eqref{eq:flag}, and $b_n(\F)\le\ex(n,\F)/\binom nr$. For the lower bound, sample $n$ distinct vertices uniformly from an extremal $N$-vertex example and pass to a subsequential limit as $N\to\infty$. Conditional on the roots, two independently sampled extensions overlap with probability $O_n(1/N)$. Thus, in the limit, \eqref{eq:flag} holds and the edge probability is $\pi(\F)$.

By \cref{thm:tetra}, a bound of $5/9+\varepsilon$ from \eqref{eq:flag} alone requires $n=\Omega(\varepsilon^{-1/6})$. Additional information about extremal examples can sharpen the bound. Baber~\cite[Section~5.1]{Baber} used a degree condition and a partial coloring to obtain $0.5615$. Jeong, Park, Im, Lee and Yang~\cite{JPILY} combined a degree condition with a seven-vertex calculation to prove $\pi(\K)<0.557789$. Using cutting planes, Lidick\'y and Volec~\cite[Table~2]{LV} report a numerical upper bound of $0.557522$ on seven vertices.

If $\pi(\K)>5/9$, then \cref{thm:tetra} is immediate. Can finite exactness fail for a known density? A result of Li and Liu~\cite[Theorem~1.1 and p.~47]{LiLiu} implies that for each $r\ge3$ some $r$-graph $H$ has rational Tur\'an density and $b_n(H)>\pi(H)$ for all $n\ge r$. Otherwise, for their fixed rational threshold $a$, we could enumerate the nonhalting inputs by testing $b_n(H)\le a$ at successive orders using real quantifier elimination. We give explicit examples with a polynomial gap.

\begin{theorem}\label{thm:pair}
Let $r=2k\ge4$, and let $q$ be a power of two with $2\le q\le r$. There are connected $r$-graphs $F\subsetneq H$ with $v(F)=k(q+1)$ and
\[
                    \pi(F)=\pi(H)=1-\frac1q.
\]
We have $b_n(F)=\pi(F)$ for every $n\ge v(F)$. There is a constant $c_{r,q}>0$ such that for every $n\ge r$,
\[
                     b_n(H)\ge\pi(H)+\frac{c_{r,q}}{n^4}.
\]
\end{theorem}

Xiang~\cite{Xiang} proved a similar obstruction for integer edge weights. Hatami and Norine~\cite{HN} found graph density inequalities with no sum of squares proof. In the graph gluing algebra graded by edge count, Blekherman, Raymond, Singh and Thomas~\cite[Corollary~2.5 of the preprint]{BRST} showed that the lowest homogeneous part of a sum of squares is itself a sum of squares.

Pikhurko and Vaughan~\cite[Section~3.4]{PV} used \emph{phantom edges} to force extra kernel vectors in exact flag certificates (see also~\cite{BP,FMPV}). We expand in the probabilities of small vertex classes. The roots restrict which monomials can occur together in a square. See \cref{sec:changes,sec:examples} for the applications and \cref{sec:proof} for the proof.

\section{Local changes in Tur\'an's construction}\label{sec:changes}

Split off classes $X\subset A$ and $Y\subset C$ of probabilities $x$ and $y$, respectively. For a pair in $X$, change the set of possible third vertices from $B$ to $(A\setminus X)\cup Y$. For a pair in $Y$, change it from $A$ to $C\setminus Y$. Leave all other triples unchanged (see \cref{fig:completions}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
    part/.style={draw=ink,line width=.7pt},
    subset/.style={draw=ink!85,line width=.6pt},
    old/.style={font=\small\sffamily,text=ochre!90!black},
    now/.style={font=\small\sffamily,text=tealEdge!90!black},
    fixed/.style={circle,inner sep=0pt,minimum size=5.3pt,fill=black},
    third/.style={fixed,fill=white,draw=black,line width=.85pt}]
  \foreach \panel/\pair in {0/X,1/Y}{
    \begin{scope}[shift={(\panel*8.05,0)}]
      \node at (0,2.12) {Fix two vertices in $\pair$};
      \foreach \x/\name in {-2.43/A,0/B,2.43/C}
        \node[text=ink] at (\x,1.52) {$\name$};
      \ifnum\panel=0
        \def\Ac{tealEdge!16}\def\Bc{ochre!17}\def\Cc{white}
        \def\Xc{white}\def\Yc{tealEdge!16}
      \else
        \def\Ac{ochre!17}\def\Bc{white}\def\Cc{tealEdge!16}
        \def\Xc{ochre!17}\def\Yc{white}
      \fi
      \foreach \x/\paint in {-2.43/\Ac,0/\Bc,2.43/\Cc}
        \path[part,fill=\paint] (\x,0) ellipse [x radius=1.10,y radius=1.24];
      \foreach \x/\paint/\name in {-2.43/\Xc/X,2.43/\Yc/Y}{
        \path[subset,fill=\paint] (\x,-.36) ellipse [x radius=.76,y radius=.67];
        \node at (\x,-.02) {$\name$};
      }
      \ifnum\panel=0
        \node[old] at (0,0) {Before};
        \node[now] at (-2.43,.72) {After};
        \node[now] at (2.43,-.70) {After};
        \foreach \dx in {-.23,.23} \node[fixed] at (-2.43+\dx,-.52) {};
        \node[third] at (2.43,-.36) {};
      \else
        \node[old] at (-2.43,.72) {Before};
        \node[now] at (2.43,.72) {After};
        \node[third] at (-2.43,-.52) {};
        \foreach \dx in {-.23,.23} \node[fixed] at (2.43+\dx,-.52) {};
      \fi
    \end{scope}
  }
  \draw[ink!30] (4.025,-1.23) -- (4.025,2.26);
\end{tikzpicture}
\caption{Which vertices form an edge with the two black dots? Shading shows all possible choices. The open circle completes $XXY$ only after the change (left) and $XYY$ only before it (right).}
\label{fig:completions}
\end{figure}

This five-class rule is a restriction of the complement of Kostochka's construction~\cite{Kos82}. To see this, use Razborov's description~\cite[Section~2 of the preprint]{RazF} in terms of the oriented graph construction of Fon-der-Flaass~\cite{FdF}. Place the vertices of $A\setminus X,B,C\setminus Y$ near $(0,-1),(1,-1),(2,-1)$, respectively, and those of $X,Y$ near $(1,2),(0,2)$, with distinct second coordinates.

Any tetrahedron would contain a pair in $X$ or a pair in $Y$, since all remaining triples follow Tur\'an's rule. If it contained a pair in $Y$, the other two vertices would lie in $C\setminus Y$, giving a missing triple with either vertex of the pair. If it contained a pair in $X$, the other two vertices would lie in $(A\setminus X)\cup Y$. Two vertices of $A\setminus X$ give a monochromatic triple with a vertex of $X$, and one vertex from each set gives the forbidden color pattern $AAC$. Two vertices of $Y$ cannot be completed by a vertex of $X$ under the new rule.

For a pair in $X$, the probability that a random third vertex completes an edge changes from $1/3$ to $1/3-x+y$. For a pair in $Y$, it drops from $1/3$ to $1/3-y$. Each changed triple contains a unique such pair. Accounting for the three positions of the third vertex gives the density loss
\begin{equation}\label{eq:cubic}
              \Delta(x,y)=3x^2(x-y)+3y^3=3x^3-3x^2y+3y^3.
\end{equation}
By AM--GM, $2x^3+y^3\ge3x^2y$, so the change never increases the density. The negative term $-3x^2y$ comes from the new triples of type $XXY$.

How could a flag square produce this negative term? The natural candidate is a cross term in $x(ax+by)^2$, with $a$ and $b$ of opposite signs. The factor $x$ outside the square corresponds to one root in $X$, with all other roots outside $X\cup Y$. If just one free vertex lies in $X\cup Y$, it can reveal a change only if it lies in $X$. A free vertex in $Y$ gives us one vertex in each marked class, too few to change any triple (see \cref{fig:roots}). This rules out the $by$ term.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
    pt/.style={circle,draw=ink,line width=.65pt,fill=white,inner sep=0pt,minimum size=17pt},
    span/.style={line width=.85pt},
    tag/.style={font=\small\sffamily,inner sep=1pt}]
  \fill[tealEdge!10,rounded corners=12pt] (-3.14,-.43) rectangle (3.14,.43);
  \draw[span,tealEdge] (-2.66,.57) -- ++(0,.14) -- ++(5.32,0) -- ++(0,-.14);
  \node[tag,tealEdge!90!black] at (0,1.05) {New edge $XXY$};
  \foreach \x/\name in {-5.32/B,-2.66/X,2.66/Y,5.32/B}
    \node[pt] at (\x,0) {$\name$};
  \node[pt,fill=ink,text=white] at (0,0) {$X$};
  \draw[span,ochre] (-5.32,-.53) -- ++(0,-.18) -- (-.06,-.71) -- ++(0,.18);
  \draw[span,ink] (.06,-.53) -- ++(0,-.18) -- (5.32,-.71) -- ++(0,.18);
  \node[ochre!90!black] at (-2.66,-1.07) {$XXB$ is deleted};
  \node[ink] at (2.66,-1.07) {$XYB$ is unchanged};
\end{tikzpicture}
\caption{The lower brackets show the vertices seen by $f(Z,U)$ and $f(Z,U')$. The two copies share the dark root, but neither sees all three vertices of the new edge $XXY$.}
\label{fig:roots}
\end{figure}

A \emph{template} assigns positive probabilities summing to one to finitely many colors and specifies which multisets of $r$ colors give edges. Color the vertices independently, apply the rule and then forget the colors. A template is $\F$-free if every sample is $\F$-free. For any such template, the two extensions in \eqref{eq:flag} are independent with the same distribution given the root colors. In particular, $Q_f$ is an average of squares of conditional means, even though $f$ has no access to the colors.

Start with an $\F$-free template $T$ of edge probability $\alpha$. From the colors of $T$, split off $s$ disjoint \emph{marked classes} of probabilities $x_1,\ldots,x_s$, reducing their parent probabilities accordingly. The old rule ignores the marks. Let $S$ be an $\F$-free rule on the refined colors agreeing with the old rule on tuples without marks. For each changed $r$-tuple, record the vector of its mark counts. Let $\D$ consist of the vectors in $\mathbb Z_{\ge0}^s$ that dominate some recorded vector coordinatewise.

Write $p(S,x)$ for the resulting edge probability. Suppose that $\Delta(x)\coloneqq\alpha-p(S,x)$ is nonzero and let $P$ be its lowest nonzero homogeneous part, of degree $d$. For $a\in\mathbb Z_{\ge0}^s$, write $x^a\coloneqq\prod_i x_i^{a_i}$ and $|a|\coloneqq\sum_i a_i$.

\begin{theorem}\label{thm:local}
Suppose that $P$ has no representation as a finite sum of the form
\begin{equation}\label{eq:representation}
             P(x)=\sum_J x^J\sum_\nu H_{J,\nu}(x)^2
\end{equation}
where $J\in\mathbb Z_{\ge0}^s$ and every monomial $x^a$ of each real polynomial $H_{J,\nu}$ satisfies
\begin{equation}\label{eq:support}
                 |J|+2|a|=d,\qquad J+a\in\D.
\end{equation}
Then there is a constant $c>0$ such that $b_n(\F)\ge\alpha+cn^{-2d}$ for every $n\ge r$. The same bound holds if we also impose every linear identity satisfied by the $n$-vertex distributions of $S$ for all sufficiently small nonnegative $x$.
\end{theorem}

Here $J$ counts the marked roots and $a$ is the exponent of a monomial in the change in a conditional mean. A negative coefficient of $x^b$ in \eqref{eq:representation} requires two distinct monomials $x^a,x^{a'}$ in the same square with $J+a+a'=b$. In particular, both $J+a$ and $J+a'$ must belong to $\D$ for the same $J$.

\begin{proof}[Proof of \cref{thm:tetra}]
Each changed triple contains a pair in $X$ or $Y$, and triples of types $XXB$ and $YY(A\setminus X)$ are deleted. Hence $\D$ consists of the pairs $(i,j)$ with $i\ge2$ or $j\ge2$. Since $d=3$, either $|J|=3$ and the square is constant, or $|J|=1$ and the square is that of a linear form. In the latter case \eqref{eq:support} permits only $x$ when $J=(1,0)$ and only $y$ when $J=(0,1)$. Thus every coefficient in \eqref{eq:representation} is nonnegative, contrary to the coefficient of $x^2y$ in \eqref{eq:cubic}. The result follows from \cref{thm:local}.
\end{proof}

The same argument gives a gap for a related problem whose limiting density is known. For a graph $J$ on four vertices, let $C(J)$ consist of the triples $vij$ with $ij\in E(J)$, where $v$ is a new vertex. Forbid, in addition to the tetrahedron, induced copies of
\[
                   C(C_4),\qquad C(2K_2),\qquad C(K_2\cup 2K_1).
\]
Passing to complements in Razborov's results~\cite[Theorem~2.1 and Claim~2.2 of the preprint]{RazF} shows that the limiting density is $5/9$ and that the five-class construction avoids all three configurations. Requiring each of these configurations to have probability zero gives a linear identity, so the last assertion of \cref{thm:local} gives the same $cn^{-6}$ gap.

\begin{remark}
One can also impose conditions coming from extremality. The degree condition in~\cite{JPILY} takes the form
\[
                   L(X_{123}X_{145})=L(X_{123}X_{456}),
\]
where $X_{ijk}$ is the indicator of the event that $\{i,j,k\}$ is an edge. If the labels are sampled independently and uniformly from a finite $3$-graph, the difference of the two sides is the variance of the conditional edge probability given the first vertex. In particular, the equation holds for every regular $3$-graph.

For the tetrahedron alone, we mention two further results without proof. Even if we impose every linear identity valid for independent uniform samples from finite regular tetrahedron-free $3$-graphs, the resulting bound is at least $5/9+c'n^{-10}$ for an absolute constant $c'>0$ and every $n\ge6$.

For each $n\ge6$, there is also a distribution with $p(L)>5/9$ satisfying these identities, \eqref{eq:flag} and $L(fg)=L(f)L(g)$ for tests on disjoint vertex sets. The same distribution satisfies the quadratic and cubic inequalities obtained by reweighting vertices using tests with any number of common roots. All these constraints are imposed simultaneously through order $n$. Whether the gap still admits a polynomial lower bound remains open.
\end{remark}

\section{The lowest degree terms of a flag square}\label{sec:proof}

We prove \cref{thm:local} with the additional linear identities. These identities hold for all admissible $x$, since each configuration probability is a polynomial in $x$. Write $\beta_n$ for the resulting maximum. We have $\alpha\le\beta_n\le b_n(\F)$ since the distribution of $T$ occurs at $x=0$. Restricting a feasible distribution to fewer labels preserves the identities, as each identity on fewer labels is also valid on the larger samples. Hence $\beta_n$ is nonincreasing.

\subsection*{Certificates and conditional means}

For any $u>\beta_n$, there is a finite list of tests of order at most $n$ such that
\begin{equation}\label{eq:dual}
                         u-p(L)=\sum_f Q_f(L)
\end{equation}
for every $n$-vertex distribution $L$ obtained from $S$, including the distribution of $T$. To see this, extend $p$ and $Q_f$ linearly to the space of invariant signed measures on the allowed $r$-graphs. Consider the convex cone of finite sums of the $Q_f$ plus the subspace of linear functionals that vanish on all distributions obtained from $S$. The functional $\beta_n L(1)-p(L)$ belongs to the closure of this cone. Otherwise, separation gives a signed measure $L$ satisfying the linear identities and all $Q_f(L)\ge0$, with $p(L)>\beta_n L(1)$. Taking all labels as roots and testing indicators shows that $L$ is nonnegative, so normalizing it contradicts the definition of $\beta_n$.

There are only finitely many orbits under relabeling. We may therefore approximate $\beta_n L(1)-p(L)$ by a single member of the cone to within $(u-\beta_n)/2$ on the uniform distribution on each orbit. Subtracting the approximation from $uL(1)-p(L)$ leaves a functional positive on every such distribution. It is a nonnegative combination of orbit probabilities, each of which is a flag square with every label rooted. Restriction to the sampled distributions now gives \eqref{eq:dual}.

Fix a test $f$ and an assignment $z$ of refined colors to its roots. Write $F_{f,z}(x)$ and $F^0_{f,z}$ for its means under the new and old rules, respectively, with only the free colors sampled. These means are defined even if $z$ has probability zero. The old mean depends only on the parent colors of the roots and is independent of $x$. If $J$ counts the marks in $z$, then
\begin{equation}\label{eq:change}
 [x^a](F_{f,z}-F^0_{f,z})\ne0 \quad\Longrightarrow\quad J+a\in\D.
\end{equation}
Indeed, use the same free colors for both rules. An assignment with mark counts $b$ can change the value of $f$ only if $J+b\in\D$. Its probability is divisible by $x^b$, so every monomial it contributes has exponent $a\ge b$ coordinatewise.

Suppose for a moment that we had a certificate \eqref{eq:dual} with $u=\alpha$. Evaluating it on $T$ would force all the old means to vanish, since every assignment of parent colors has positive probability. An assignment with counts $J$ has probability $x^J$ times a polynomial with positive constant term. Thus its first nonzero contribution, if any, would be a positive multiple of $x^J$ times the square of the lowest homogeneous part of $F_{f,z}-F^0_{f,z}$. Such contributions cannot cancel on the positive orthant. This gives \eqref{eq:representation} with \eqref{eq:support} for an exact certificate.

\subsection*{Certificates with a small error}

Suppose the conclusion of \cref{thm:local} fails. Then $\inf_{n\ge r}n^{2d}(\beta_n-\alpha)=0$. Since $\beta_n$ decreases to a limit at least $\alpha$, we can choose a sequence of orders $n\to\infty$ and numbers $u_n>\beta_n$ such that
\[
                      \delta_n\coloneqq u_n-\alpha=o(n^{-2d}).
\]
Indeed, if $\beta_n=\alpha$ at one order, equality persists at all larger orders. Use \eqref{eq:dual} with $u=u_n$. Both the number of tests and their coefficients may now depend on $n$.

To take square roots of the root probabilities, reserve for each mark $i$ a portion of probability $\rho_i>0$ in its parent color. Choose the portions disjoint and small enough to leave a positive remainder in each parent color. Split portion $i$ into its marked and unmarked parts with respective probabilities
\[
             x_i=\rho_i\sin^2\theta_i,\qquad
             \rho_i-x_i=\rho_i\cos^2\theta_i.
\]
Both rules treat vertices in the unmarked part as ordinary vertices of the parent color. In a root assignment $z$, distinguish these unmarked parts from the fixed remainders. Let $B_z$ be the product of one factor per root, using $\sqrt{\rho_i}\sin\theta_i$ or $\sqrt{\rho_i}\cos\theta_i$ for the two parts of portion $i$ and the positive square root of the probability for a fixed remainder. Thus $B_z^2$ is the probability of $z$.

Index the coordinates of two vectors by pairs $(f,z)$, where $f$ is a test in \eqref{eq:dual} and $z$ is an assignment of colors to its roots. Set
\[
 G=\big(B_z(F_{f,z}-F^0_{f,z})\big)_{f,z},
 \qquad V=\big(B_z F^0_{f,z}\big)_{f,z}.
\]
By conditional independence, applying \eqref{eq:dual} to $S$ and $T$ gives
\[
           \norm{G+V}^2=\delta_n+\Delta(x),\qquad
           \norm V^2=\delta_n.
\]
Each coordinate of $G$ and $V$ is a trigonometric polynomial of degree at most $n$ in each angle. Each root contributes at most one to the degree and each free vertex at most two.

At angles of order $1/n$, the marked probabilities are of order $1/n^2$. Multiplying the squared norms by $n^{2d}$ will preserve the degree-$d$ part of $\Delta$ in the limit. To control the norms at larger angles as well, put
\[
 K_n(t)\coloneqq \frac{\sin(nt)}{n\sin t},\qquad
 W(\theta)\coloneqq\prod_{i=1}^s K_n(\theta_i)^d,\qquad
 U(\theta)\coloneqq n^d W(\theta)G(\theta).
\]
By the geometric sum formula, $K_n$ extends to an even trigonometric polynomial of degree $n-1$ with $K_n(0)=1$, $|K_n(t)|\le1$ and $|K_n(t)\sin t|\le1/n$. For each monomial $x^b$ of $\Delta$, choose $a\le b$ with $|a|=d$. Since $\rho_i\le1$ and $a_i\le d$, we have
\[
       |W|^2x^b\le\prod_{i=1}^s |K_n(\theta_i)\sin\theta_i|^{2a_i}
                          \le n^{-2d}.
\]
Thus $n^{2d}W^2\Delta(x)=O(1)$ uniformly in the real angles. The two squared norm identities give $\norm{n^d W(G+V)}=O(1)$ and $\norm{n^d WV}\le n^d\sqrt{\delta_n}=o(1)$, so $\norm U=O(1)$. Subtracting the identities and multiplying by $n^{2d}W^2$ gives
\begin{equation}\label{eq:error}
     \norm U^2-n^{2d}W^2\Delta(x)=-2\langle U,n^d WV\rangle=o(1)
\end{equation}
uniformly in $\theta$.

\subsection*{Recovering the lowest degree}

To compare Taylor coefficients in \eqref{eq:error}, put $\theta=t/n$. Each coordinate of $U$ has degree at most $(d+1)n$ in each angle, and the error on the right has degree at most $2(d+1)n$. A trigonometric polynomial of degree $m$ bounded by $M$ on the real axis has modulus at most $M e^{m|\operatorname{Im} z|}$ at $z\in\mathbb C$. Indeed, for $\operatorname{Im} z\ge0$, multiply by $e^{imz}$ and apply the maximum modulus principle to the resulting polynomial in $e^{iz}$. For the other half-plane, replace $z$ by $-z$.

Applying this estimate in each variable bounds the rescaled polynomials on $|t_i|\le1$ by a constant times their suprema over real angles. For $U$, apply the estimate to scalar projections onto unit vectors. By Cauchy's estimates, the coefficient vectors of $U(t/n)$ through degree $2d$ are bounded in norm, while the corresponding coefficients of the error tend to zero. Since $W(0)=1$ and $x_i(t/n)$ starts with $\rho_i t_i^2/n^2$, the Taylor polynomial of $n^{2d}W(t/n)^2\Delta(x(t/n))$ through degree $2d$ is exactly
\[
                         P(\rho_1t_1^2,\ldots,\rho_st_s^2).
\]

Group the coordinates of $U(t/n)$ by the vector $J$ of marked root counts. By \eqref{eq:change} every Taylor monomial in group $J$ has the form
\begin{equation}\label{eq:parity}
                         t^{J+2a},\qquad J+a\in\D.
\end{equation}
Each marked root contributes one sine, and after factoring out $t^J$ all remaining factors are even in each variable. Higher powers preserve membership in $\D$.

Only finitely many pairs $(J,a)$ occur through degree $2d$, independently of $n$. For each $J$, take the Gram matrix of the coefficient vectors through this degree, using zero vectors for absent terms. The entries are bounded, so along a subsequence all these matrices converge. Each limit is positive semidefinite and hence is the Gram matrix of finitely many real vectors. Use these vectors as coefficients of a vector polynomial $U_J(t)$ satisfying \eqref{eq:parity}. The coefficients of a squared norm are sums of Gram matrix entries. Thus \eqref{eq:error} gives agreement through degree $2d$ between
\[
                      \sum_J\norm{U_J(t)}^2
            \quad\text{and}\quad P(\rho_1t_1^2,\ldots,\rho_st_s^2).
\]
If the least degree among the $U_J$ were $j<d$, their degree-$j$ parts would give a nonzero sum of squares in degree $2j$, a contradiction. Thus only the degree-$d$ parts contribute in degree $2d$. By \eqref{eq:parity}, factoring out $t^J$ leaves polynomials in the $t_i^2$ whose monomials satisfy \eqref{eq:support}. Setting $x_i=\rho_i t_i^2$ and absorbing positive constants into the squares gives \eqref{eq:representation}, a contradiction.\hfill$\square$

\section{Two forbidden hypergraphs of the same density}\label{sec:examples}

Fix $r=2k$ and $q$ as in \cref{thm:pair}. Take $q+1$ disjoint $k$-sets $P_1,\ldots,P_{q+1}$, called \emph{blocks}. The \emph{core} $F$ has the $\binom{q+1}2$ edges $P_i\cup P_j$ with $i<j$. For each $q$-set $A$ contained in at least one core edge, take a private set $D_A$ of $r-1$ new vertices and add the $q$ edges $D_A\cup\{v\}$ with $v\in A$. The private sets are pairwise disjoint. The resulting $r$-graph $H$ is connected.

For $r=4$ and $q=2$, every pair of core vertices lies in a core edge (see \cref{fig:blocks}). Each gets a private triple, so $H$ has $6+3\binom62=51$ vertices.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
    dot/.style={circle,fill=ink,draw=white,line width=.4pt,inner sep=0pt,minimum size=5.4pt},
    chosen/.style={dot,minimum size=7.2pt},
    tag/.style={font=\footnotesize\sffamily,text=ink}]
  \begin{scope}[shift={(-3.65,0)}]
    \coordinate (P) at (-2,-.89);
    \coordinate (Q) at (2,-.89);
    \coordinate (R) at (0,1.12);
    \foreach \first/\last/\colour in {P/Q/ink,P/R/tealEdge,Q/R/ochre}{
      \path[draw=\colour,fill=\colour!9,fill opacity=.65,line width=29pt,
            draw opacity=.11,line cap=round] (\first) -- (\last);
    }
    \foreach \first/\last/\colour in {P/Q/ink,P/R/tealEdge,Q/R/ochre}{
      \path let \p1=($(\last)-(\first)$),\n1={atan2(\y1,\x1)} in
        [draw=\colour,line width=.8pt]
        ($(\first)+(\n1-90:.52)$) -- ($(\last)+(\n1-90:.52)$)
        arc[start angle=\n1-90,delta angle=180,radius=.52]
        -- ($(\first)+(\n1+90:.52)$) arc[start angle=\n1+90,delta angle=180,radius=.52] -- cycle;
    }
    \node[dot] at ($(P)+(-.215,0)$) {};
    \node[dot] at ($(Q)+(.215,0)$) {};
    \foreach \x in {-.215,.215} \node[dot] at ($(R)+(\x,0)$) {};
    \node[chosen,label=below:$u$] at ($(P)+(.215,0)$) {};
    \node[chosen,label=below:$v$] at ($(Q)+(-.215,0)$) {};
    \node at ($(P)+(-.87,0)$) {$P_1$};
    \node at ($(Q)+(.87,0)$) {$P_2$};
    \node at ($(R)+(0,.79)$) {$P_3$};
    \node[tag] at (0,-1.88) {The three edges of $F$};
  \end{scope}
  \draw[ink!28] (0,-1.98)--(0,1.96);
  \begin{scope}[shift={(3.64,0)}]
    \path[fill=tealEdge!12] (-1,.1) ellipse [x radius=1.64,y radius=1.49];
    \path[fill=ochre!16,fill opacity=.75] (1,.1) ellipse [x radius=1.64,y radius=1.49];
    \draw[tealEdge,line width=.85pt] (-1,.1) ellipse [x radius=1.64,y radius=1.49];
    \draw[ochre,line width=.85pt] (1,.1) ellipse [x radius=1.64,y radius=1.49];
    \node[chosen,label=below:$u$] at (-1.82,.1) {};
    \node[chosen,label=below:$v$] at (1.82,.1) {};
    \foreach \y/\vertex in {.76/a,.1/b,-.56/c}
      \node[dot,label={[label distance=0pt]right:$\vertex$}] at (-.12,\y) {};
    \node at (0,1.92) {$D_{\{u,v\}}=\{a,b,c\}$};
    \node[tag] at (0,-1.88) {The two edges added for $\{u,v\}$};
  \end{scope}
\end{tikzpicture}
\caption{Each outline encloses one edge. For $r=4$ and $q=2$, repeat the step on the right for all 15 pairs.}
\label{fig:blocks}
\end{figure}

\subsection*{An exact flag bound for the core}

Sidorenko~\cite{Sid} determined the density of $F$ (see also Keevash and Sudakov~\cite[Section~4]{KS}). For the lower bound, choose colors independently and uniformly from the group $\Gamma\coloneqq\mathbb F_2^{\log_2 q}$. Make an $r$-set an edge if the sum of its colors is nonzero. The edge probability is $1-1/q$. Two of the $q+1$ blocks have the same color sum, so their union is a nonedge.

For the upper bound, we apply the clique inequality of Bodn\'ar~\cite[Remark~17 of the preprint]{Bodnar} to a graph on blocks. We give the calculation to keep track of the number of labels. Fix a feasible $L$ for $b_{k(q+1)}(F)$ and partition the labels into $q+1$ blocks of size $k$. Join two blocks when their union is an edge. Let $p_t$ be the probability that the first $t$ blocks form a clique in this graph. Then $p_1=1$, $p_2=p(L)$ and $p_{q+1}=0$.

For $2\le t\le q$, let $a_t$ be the probability that the first $t+1$ blocks form a clique except possibly for the edge between the last two. Put $\lambda_t\coloneqq(q-t+1)/q$ for $2\le t\le q+1$. Root the first $t-1$ blocks and use one free block. Take the test given by the indicator of a clique on all $t$ blocks minus $\lambda_t$ times the indicator of a clique on the root blocks. The two copies of this test use $k(t+1)\le k(q+1)$ labels. Expanding \eqref{eq:flag} gives
\[
                   a_t\ge 2\lambda_t p_t-\lambda_t^2 p_{t-1}.
\]
If the first $t$ blocks form a clique, count the $(t-1)$-subsets of this clique contained in the neighborhood of the next block. Otherwise set the count equal to zero. By symmetry the expected count is $t a_t$. The count is $t$ on a clique of size $t+1$ and at most one otherwise, so $t a_t\le p_t+(t-1)p_{t+1}$. Since $t\lambda_t=1+(t-1)\lambda_{t+1}$, the two inequalities give
\[
         (t-1)(p_{t+1}-\lambda_{t+1}p_t)
                \ge t\lambda_t(p_t-\lambda_t p_{t-1}).
\]
Starting with $p_{q+1}=\lambda_{q+1}=0$ and working backward, we obtain $p_2\le\lambda_2=1-1/q$. This proves $b_n(F)=\pi(F)=1-1/q$ for all $n\ge k(q+1)$.

\subsection*{Adding the private sets}

Since $F\subset H$, we have $\pi(H)\ge\pi(F)$. For the reverse inequality, we will extend a copy of $F$ by finding many common neighbors for each $q$-set in a core edge. Suppose $\pi(H)>1-1/q$ and fix $a$ strictly between these two numbers. Start with an $H$-free $r$-graph on $N$ vertices of density at least $a+\varepsilon$ for some fixed $\varepsilon>0$ and arbitrarily large $N$. Repeatedly delete a vertex of degree below $a\binom{m-1}{r-1}$, where $m$ is the current number of vertices, until every vertex meets the degree threshold. The excess of the edge count over $a\binom mr$ never decreases, so the remaining order $m$ satisfies $\binom mr\ge\varepsilon\binom Nr$. The remaining $r$-graph has density at least $a>\pi(F)$ and hence contains $F$ for large $N$.

For each vertex, at most $\binom m{r-1}-a\binom{m-1}{r-1}$ of the $(r-1)$-sets lie outside its link. By the union bound, the common link of any $q$ vertices therefore has size at least
\[
                 \big(1-q(1-a)-o(1)\big)\binom m{r-1}.
\]
As $a>1-1/q$, this is $\Omega(m^{r-1})$. At each step, only $O(m^{r-2})$ sets meet the core or a previously chosen private set, since $H$ is fixed. We can therefore choose the private sets successively to complete a copy of $H$. This contradiction proves $\pi(H)=\pi(F)$.

\subsection*{Changing the group construction}

We now use the same private sets to prevent a copy of $H$ when we add a new edge type. Fix a nonzero element of $\Gamma$ and denote it by $1$. In each color $i\in\Gamma$, choose a small class $B_i$. Only $B_0=X$ and $B_1=Y$ have variable probabilities $x$ and $y$. All the other $B_i$ have fixed probabilities $b_i>0$.

Outside the $B_i$, choose $r-q$ disjoint classes of fixed positive probabilities. We want the type $R$ consisting of one vertex from each of the $q$ classes $B_i$ and one from each further class to have color sum zero. For $q\ge4$, the sum of all group elements is zero, since each binary coordinate is $1$ on $q/2$ elements. In this case, take all further classes in color $0$. For $q=2$, we have $r-q\ge2$, so take one in color $1$ and the rest in color $0$. Choose all fixed probabilities small enough to leave a positive remainder in each color.

Add the type $R$. For each $i\in\Gamma$, delete the type obtained from $R$ by replacing $B_i$ by a second occurrence of $B_{j(i)}$, where $j(0)=1$ and $j(i)=0$ for $i\ne0$. Each deleted type has nonzero color sum. For $q=2$, the three types agree on the $r-2$ fixed classes. On the two remaining vertices we add $XY$ and delete $XX$ and $YY$.

Suppose the new rule admits a copy of $H$. Two blocks of its core have equal sums, so their union must be of the newly added type $R$. In that edge, take the $q$ vertices $v_i\in B_i$ as $A$. Let $i\in\Gamma$ be the color sum of the private set $D_A$. Then $D_A\cup\{v_i\}$ has sum zero, so it too has type $R$. But $D_A\cup\{v_{j(i)}\}$ now has one of the deleted types. This contradiction proves that the new rule is $H$-free.

Let $K$ be $r!$ times the product of the fixed class probabilities in $R$. The added type has probability $Kxy$. Each deletion repeats one class and so halves the multinomial coefficient. The deletions indexed by $0$ and $1$ have probabilities $Ky^2/2$ and $Kx^2/2$, respectively. Every other deletion has probability $Kx^2y/(2b_i)$. Hence
\[
        \Delta(x,y)=\frac K2\left((x-y)^2+
                        x^2y\sum_{i\in\Gamma\setminus\{0,1\}}\frac1{b_i}\right).
\]
Every change requires at least two marked vertices. Thus \eqref{eq:support} would give $|J|+|a|\ge2$ and $|J|+2|a|=2$, forcing $a=0$. All coefficients in \eqref{eq:representation} would be nonnegative, whereas the coefficient of $xy$ is $-K$. Applying \cref{thm:local} with $d=2$ completes the proof of \cref{thm:pair}.\hfill$\square$

\begingroup
\small

\endgroup
\end{document}